\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=25mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{pine}{HTML}{006453}
\definecolor{ink}{HTML}{122F35}
\usepackage[colorlinks=true,allcolors=pine,pdfencoding=auto,
 pdftitle={Frankl-completeness above a fixed pair and sharp counts through twelve marks},
 pdfauthor={Shenhao Huang},pdfsubject={Research preprint, version 1. Primarily AI-generated, without independent human peer review.},
 pdfkeywords={Frankl-completeness, union-closed families, Boolean cube, edge isoperimetry, Lean 4}]{hyperref}
\fancypagestyle{first}{\fancyhead{}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\rev}{782435c10c801c827ce650c4c2587f2c34072637f697d10e9ea1824675dbd7e7}
\newcommand{\src}[2]{\href{https://github.com/shenhuang343/frankl/blob/\rev/#1}{#2}}
\newcommand{\tree}{\href{https://github.com/shenhuang343/frankl/tree/\rev}{source tree}}
\newcommand{\sid}[1]{\src{formal/Frankl/#1.lean}{\texttt{#1}}}
\newcommand{\ep}{\varnothing}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\E}{\mathbb E}
\newcommand{\ph}{\varphi}
\newcommand{\cf}{\mathcal C}
\begin{document}
\thispagestyle{first}
\noindent{\sffamily\small\bfseries\color{pine} EXTREMAL SET THEORY \quad / \quad RESEARCH PREPRINT \quad / \quad v1}
\par\medskip
\noindent{\color{ink}\LARGE\bfseries Frankl-completeness above a fixed pair\\[3pt]and sharp counts through twelve marks}\par\medskip
\noindent\href{https://orcid.org/0009-0009-0442-9959}{\textbf{Shenhao Huang}}
\hfill 30 December 2026\par
\noindent{\small Southwest Petroleum University \enspace $\cdot$ \enspace
\href{https://orcid.org/0009-0009-0442-9959}{ORCID 0009-0009-0442-9959}}\par\medskip
\hrule\smallskip
\begin{abstract}
Fix a pair among $n$ marked elements. If a union-closed family
contains at least $(433/512)2^{n-2}$ distinct subsets of the marks
containing the pair, some mark occurs in at least half the family,
even when other sets use arbitrarily many unmarked elements.
Rounding up gives the sharp count for $2\le n\le12$.
We reduce the weight criterion for Frankl-completeness to two
inequalities on smaller cubes and bound a sum of squared directional
imbalances by reflection. A construction from binary segments gives
failures of marked abundance with $\lfloor L2^{n-2}\rfloor$ prescribed
sets above the pair for every $n\ge5$. The maximum fraction allowing
failure converges monotonically to a limit in $[L,433/512]$, where
$L\approx0.844744041716$.
\end{abstract}
\noindent{\small\textbf{Status.} Primarily AI-generated by OpenAI Codex.
The author's understanding of the arguments is partial.
There has been no independent human peer review.}

\section{The fixed-pair problem}
All families are finite and consist of distinct finite sets, called rows.
A family $H$ is \emph{union-closed} if it contains $X\cup Y$ for
all $X,Y\in H$. An element is \emph{abundant} in $H$ if it occurs in
at least half its rows. Frankl's conjecture asks for such an element
in every union-closed family with a nonempty row~\cite{survey}.
Here we ask which prescriptions force abundance among specified marks.

Let $V=W\sqcup\{p,q\}$ with $p\ne q$, $m=|W|$ and $n=m+2$.
Call the elements of $V$ marks. An \emph{extension} of a prescription
$P$ is a union-closed family $H\supseteq P$. Both may use elements
outside $V$. Call $P$ \emph{Frankl-complete} (FC) on $V$ if every
extension has an abundant mark. A \emph{failure} is a prescription admitting an extension
with all marks strictly below half. Unmarked elements may still be
abundant. The general conjecture remains open.

Let $\langle P\rangle$ be the family of unions from $P$, including the empty union. Write
\[
 A=\{X\subseteq W\mid X\cup\{p,q\}\in\langle P\rangle\}.
\]
Thus $|A|$ counts internal rows (subsets of $V$) containing the fixed pair.

\begin{theorem}\label{thm:upper}
If $512|A|\ge433\cdot2^m$, then every union-closed $H\supseteq P$
has a mark $j$ satisfying
\begin{equation}\label{eq:aug}
 2|\{X\in H\mid j\in X\}|\ \ge\ |H\cup\{\ep\}|.
\end{equation}
Some mark exceeds half in $H$ if $\ep\notin H$ or if $H$ has no internal singleton or pair.
\end{theorem}

\begin{theorem}\label{thm:limit}
Write $M_m$ for the largest value of $|A|$ in a failure. For
$2\le n\le12$ the least sufficient count is
$M_m+1=\lceil (433/512)2^m\rceil$, as follows.
\begin{center}\normalfont
\begin{tabular}{@{}lrrrrrrrrrrr@{}}
\toprule
Marks $n$ &2&3&4&5&6&7&8&9&10&11&12\\
\midrule
Largest failure $M_m$ &0&1&3&6&13&27&54&108&216&432&865\\
Least sufficient count &1&2&4&7&14&28&55&109&217&433&866\\
\bottomrule
\end{tabular}
\end{center}
There is a constant $L$ with
\[
 0.844744041715625600724382725848<L<0.844744041715625600724382725849
\]
such that every $m\ge3$ admits a failure with exactly
$\lfloor L2^m\rfloor$ rows above the pair. The fractions $M_m/2^m$
are nondecreasing and converge to a number $R$ satisfying
\[
 L\le R\le433/512,\qquad 0\le R-L<0.0009591 .
\]
\end{theorem}

Every extension contains
$P_A=\{X\cup\{p,q\}\mid X\in A\}$, since each of its rows is the
union of a nonempty subfamily of $P$. We can discard all other requirements when proving sufficiency.
Conversely, $A$ is union-closed, so $P_A$ generates exactly the same
face and any failure for $P$ witnesses failure for $P_A$. Thus $M_m$
can be computed using only prescriptions of this special form.
The empty prescription and $H=\{\ep\}$ show that zero is attainable.

\paragraph{Context.}
Poonen's weight criterion~\cite{poonen,errata} addresses all extensions
at once. Pulaj~\cite{pulaj} gives a cutting-plane method and shows
the limitations of testing a restricted list of families. Our starting
point is the single-face form of the criterion in~\cite{flow}.
We retain all increasing upper sections allowed by the prescription.
For a fixed pair, two types of sections suffice in the density range
of interest. The main difficulty is choosing the \emph{same} weights
for both types. Earlier estimates in the project gave
\src{fc/pair-face.md}{$55/64$} and
\src{fc/pair-density.md}{$217/256$}. The improvement to $433/512$
uses a comparison between the missing fractions of two different
sections, followed by a second split in a direction of large imbalance.

\section{Two tests on smaller cubes}\label{sec:tests}
On any cube $2^S$ take a uniformly random subset $X$ of $S$. Call $D\subseteq2^S$
\emph{increasing} if it contains every superset in the cube of each
of its members. For such a family put $u(D)=1-\Pr(D)$ and
\[
 d_i(D)=\Pr(D,\ i\in X)-\Pr(D,\ i\notin X),\qquad
 s(D)=\sum_i d_i(D),\qquad T(D)=\sum_i d_i(D)^2 .
\]
Write $C_f(D)=\sum_i f_i d_i(D)$, summing over $S$ in each case.
The missing fractions in the lower and upper sections at $i$ are
$u+d_i$ and $u-d_i$. Hence $0\le d_i\le\min(u,1-u)$. Pairing
along edges gives $2^{|S|}d_i$ boundary edges in direction $i$.

For $Q\subseteq 2^S$, let $Q_{i0}$ and $Q_{i1}$ be its sections in
$2^{S\setminus\{i\}}$, with the coordinate $i$ suppressed.
We recall the following criterion, including the strict form used
here. Appendix~\ref{app:face} gives a proof.
\begin{lemma}[Single-face criterion]\label{lem:face}
For $V\ne\ep$ and $Q\subseteq 2^V$, completeness on $V$ is
equivalent to the existence of nonnegative weights $f$ on $V$ of
positive sum such that for each $i\in V$
\begin{equation}\label{eq:single}
 C_f(D)\ge f_i u(D)
 \qquad(D\supseteq Q_{i1}\ \text{increasing on }V\setminus\{i\}).
\end{equation}
Such weights give $\sum_i f_i(2|\{X\in H\mid i\in X\}|-|H|)\ge0$
for every extension $H$. The sum is positive if all weights are
positive, $\ep\in H$, and $H$ contains a minimal nonempty internal
row of size at least three.
\end{lemma}

We also use the elementary cube bounds
\begin{equation}\label{eq:easy}
 s(D)\ge\min(2v,1-v),\qquad v=\min(u(D),1-u(D)).
\end{equation}
These follow from the edge profile in Section~\ref{sec:cube}.

\begin{proposition}\label{prop:two}
Fix $F>0$ and $A\subseteq2^W$. If $P_A$ is FC on $V$, there are
weights $w_i\ge0$ on $W$ satisfying
\begin{align}
 C_w(D)&\ge Fu &&(D\supseteq A,\ u=u(D)),\label{eq:pr}\\
 (3+t)w_i&\le F(1-t)+C_w(E)
 &&(i\in W,\ E\supseteq A_{i1},\ t=u(E)).\label{eq:au}
\end{align}
Here $D,E$ range over increasing families on $W,W\setminus\{i\}$,
respectively. Conversely, if all $t$ in~\eqref{eq:au} are at most
$1/3$, these inequalities suffice. This last hypothesis holds
whenever $|A|\ge (5/6)2^m$.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:face} to $P_A$. In direction $p$ choose the
upper family requiring $q$ and membership in $D$ on $W$. Multiplying
by two gives $(1+u)f_p\le (1-u)f_q+C_f(D)$. Interchange $p,q$
and add to get~\eqref{eq:pr} for $w=f|_W$ and $F=f_p+f_q$.
In direction $i\in W$ require $p,q$ and membership in $E$. Multiplying
by four gives~\eqref{eq:au}. With $E$ full, $3w_i\le F$ for every
$i$, so $F>0$ and we can rescale.

For sufficiency set $F=540$. Increase every weight below 135 to
135. This preserves~\eqref{eq:pr} and each auxiliary
inequality~\eqref{eq:au} with unchanged left side. For a raised
weight use $s(E)\ge2t$ and
\[
 540(1-t)+135\cdot2t-135(3+t)=135(1-3t)\ge0 .
\]
Now $135\le w_i\le180$. Set $f_p=f_q=270$ and $f_i=w_i$ elsewhere.

In~\eqref{eq:single} at $p$ split the increasing family at $q$
into $D_0\subseteq D_1$. Twice the margin is
$C_w(D_0)+C_w(D_1)-540u(D_1)\ge0$ by~\eqref{eq:pr}, since
$D_1\supseteq A$. The same applies at $q$.

At $i\in W$ let the four sections in order $00,01,10,11$ at $p,q$
have densities $x,y,z,1-t$ and boundaries $r_0,r_1,r_2,s(E)$,
with $E$ last. Thus $x\le y,z\le1-t$ and $E\supseteq A_{i1}$.
The two distinguished coordinates together contribute $540(1-t-x)$
to four times the weighted boundary. Thus four times the margin
is at least
\begin{align*}
 &540(1-t)-(3+t)w_i+C_w(E)\\
 &\qquad +(w_i-540)x+w_i(y+z)+135(r_0+r_1+r_2).
\end{align*}
For $x\le1/2$, $r_0\ge x$, so the second line is at least
$(3w_i-405)x\ge0$ and the first is nonnegative by~\eqref{eq:au}.
For $x\ge1/2$ the first three missing fractions lie in $[t,1/2]$.
By~\eqref{eq:easy} each of $r_0,r_1,r_2$ is at least $3t/2$
and $s(E)\ge2t$. The terms in $x,y,z$ give at least
$(3w_i-540)(1-t)$ since $3w_i\le540$. The resulting margin is at
least $(135\cdot13/2-4w_i)t\ge0$. This proves~\eqref{eq:single}.
Finally the missing fraction of each $A_{i1}$ is at most twice
that of $A$.
\end{proof}

\section{Boundary and second moment}\label{sec:cube}
The principal inequality~\eqref{eq:pr} is hardest when $s(D)$ is
small. We will make the lower bound on $w_i$ increase with $d_i(D)$,
so that a lower bound on $T(D)$ can compensate for a small boundary.

\subsection{The edge profile}
For $k\ge0$ let $B(k)$ count the total number of one-bits of
$0,\ldots,k-1$. For $0\le k\le2^r$ put
\[
 \Phi_r(k)=rk-2B(k),\qquad \ph(k/2^r)=2^{-r}\Phi_r(k).
\]
The second expression is well defined by $B(2k)=2B(k)+k$.
The first is the number of edges leaving the binary initial segment
of size $k$, since its internal edges are counted once by turning
off a one-bit. Complementing the cube and then splitting at the
highest bit give
\begin{equation}\label{eq:fold}
 \ph(x)=\ph(1-x),\qquad
 \ph(x)=x+\tfrac12\ph(2x)\quad(0\le x\le1/2)
\end{equation}
for dyadic arguments.

\begin{lemma}\label{lem:profile}
Every increasing family of missing fraction $u$ has $s\ge\ph(u)$.
For $0\le v\le1/2$ dyadic, $\ph(v)\ge\min(2v,1-v)$.
\end{lemma}
\begin{proof}
For completeness we give the binary edge argument~\cite{hart}.
One has
\[
 B(a+b)\ge B(a)+B(b)+\min(a,b).
\]
Induct on $a+b$, with zero arguments immediate. In addition to the
even formula use $B(2k+1)=B(k)+B(k+1)+k$. For arguments $2i,2j$
the claim doubles the smaller instance. For $2i,2j+1$ the extra
terms are at least $\min(i,j)+\min(i,j+1)=\min(2i,2j+1)$.
For $2i+1,2j+1$ expand $2B(i+j+1)$ using the two splits
$(i,j+1),(i+1,j)$. The extra terms are at least
$1+\min(i,j+1)+\min(i+1,j)\ge2\min(i,j)+1$.
Now split any set of cube vertices into halves of sizes $a,b$.
By induction on dimension the internal edges number at most
$B(a)+B(b)+\min(a,b)\le B(a+b)$. Applying this to the missing
vertices proves the first assertion.

For $v\le1/4$ use $\ph(2v)\ge2v$ from~\eqref{eq:fold}.
For $1/4\le v\le1/2$ apply induction on the dyadic denominator
to $\ph(1-2v)$, giving
$\ph(v)\ge v+\min(1-2v,v)$. The base $v=0$ is immediate.
\end{proof}

\paragraph{Affine estimates.}
We collect all finer lower bounds for $\ph$ in
Table~\ref{tab:profile}. Each holds throughout its indicated interval
at dyadic arguments. Here is a short finite verification with exact
rational arithmetic. For real $x\in[0,1]$ put $y=\min(x,1-x)$ and
\[
 \psi_0(x)=\min(2y,1-y),\qquad
 \psi_{j+1}(x)=y+\tfrac12\psi_j(2y).
\]
Lemma~\ref{lem:profile} and~\eqref{eq:fold} imply $\ph\ge\psi_j$
on dyadics. All knots of $\psi_0$ lie in $\frac16\mathbb Z$.
Each further step at most doubles the grid denominator. Thus the
minimum of $\psi_9(x)-(\alpha x+\beta)$ on $[l,h]$ is attained at
$l,h$ or an intervening multiple of $1/3072$. The following loop
reproduces the check for each entry $(l,h,\alpha x+\beta)$.
\begin{verbatim}
points = {l,h} union {k/3072 : k integral, 3072*l < k < 3072*h}
for x in points:
    z = x
    value = 0
    for j in 0,...,8:
        z = min(z,1-z)
        value = value + z/2^j
        z = 2*z
    z = min(z,1-z)
    assert value + min(2*z,1-z)/512 >= alpha*x + beta
\end{verbatim}
There are 2,998 point checks counting intervals separately.
The minimum slack is $1/512$ on $[59/320,95/512]$ and $1/384$
on $[1/128,3/64]$. It is zero in every other entry.
\begin{table}[ht]
\centering\small
\caption{Lower bounds for the binary edge profile $\ph(x)$ on $[l,h]$.}
\label{tab:profile}
\begin{tabular}{@{}rrl@{\qquad\qquad}rrl@{}}
\toprule
$l$&$h$&Lower bound&$l$&$h$&Lower bound\\
\midrule
$0$&$1/32$&$5x$ & $0$&$79/256$&$2x$\\
$1/32$&$3/64$&$4x+1/32$ & $0$&$1/6$&$3x$\\
$3/64$&$7/128$&$3x+5/64$ & $1/6$&$23/100$&$1/2$\\
$7/128$&$15/256$&$2x+17/128$ & $0$&$1/12$&$4x$\\
$15/256$&$1/16$&$1/4$ & $1/12$&$1/8$&$x+1/4$\\
$1/16$&$1/8$&$2x+1/8$ & $15/128$&$1/8$&$1/2-x$\\
$1/8$&$1/6$&$3x$ & $1/8$&$17/128$&$5x-1/4$\\
$1/6$&$95/512$&$1/2$ & $7/48$&$39/250$&$x+5/16$\\
\cmidrule(r){1-3}
$17/128$&$9/64$&$3x+1/64$ & $59/320$&$95/512$&$7/8-2x$\\
$9/64$&$39/256$&$8x/3+1/16$ & $1/128$&$3/64$&$4x+1/48$\\
$39/256$&$79/512$&$x+81/256$ & $0$&$1/96$&$7x$\\
&&& $1/4$&$13/48$&$4x-1/2$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Reflection in the cube}
\begin{lemma}\label{lem:moment}
For an increasing family $D$ with missing fraction $u$,
\begin{equation}\label{eq:moment}
 T\ge M(u,s):=\tfrac32u(1-u)-\tfrac3{10}s-\tfrac1{30}s^2 .
\end{equation}
\end{lemma}
\begin{proof}
Dimension zero is immediate. Set $h=1-u$, $V_0=h(1-h)$ and
choose $j$ with $d=d_j=\max_i d_i$. Expand $f=\ind_D$ in products
of the independent uniform signs $2\ind_{i\in X}-1$.
Let $a_k$ be the sum of squared coefficients at level $k$.
Orthogonality gives $\sum_{k\ge1}a_k=V_0$ and $a_1=T$.
Flipping $i$ gives expected squared change $2d_i$ by monotonicity,
and four times the sum of squared coefficients involving $i$ by
orthogonality. Thus $s=2\sum_k k a_k$. With $O=\sum_{k\ \mathrm{odd}}a_k$
we obtain
\[
 s/2+T-2V_0=\sum_{k\ge3}(k-2)a_k\ge O-T.
\]

Writing $\bar X$ for the complementary input, we also have
$2O=h-\E[f(X)f(\bar X)]$. Conditional on the bit $j$, the two
factors are increasing and decreasing functions of the remaining
bits with means $h-d,h+d$ in some order. Their product expectation
is at most the product of the means. Indeed, induct on the number of
bits, conditioning on one bit. For section means $a_0\le a_1$ and
$b_0\ge b_1$, the product of the means exceeds the mean of the two
section products by $(a_1-a_0)(b_0-b_1)/4$. Therefore
$2O\ge V_0+d^2$, and $s+4T\ge5V_0+d^2$.
Since $T\le ds$ and $d^2\ge 2ds/3-s^2/9$, rearranging gives
\eqref{eq:moment}.
\end{proof}
The derivative of $M(u,s)$ in $s$ on $[0,1]$ lies in $[-1/2,0]$.
Hence $M(u,s)\ge M(u,s_0)-(s-s_0)/2$ for $0\le s_0\le s\le1$.

\section{A common choice of weights}\label{sec:weights}
Assume $|A|/2^m\ge433/512$ and put $a=79/256$, so $A$ misses
at most $a/2$ of its cube. We prove~\eqref{eq:pr} and~\eqref{eq:au}
at scale $F=540$. Set
\[
 v_i=1-\Pr(A_{i1}),\qquad
 x_i=1-\Pr(\mathord{\uparrow}A_{i0}),\qquad
 K=\max(\{0\}\cup\{v_i\mid i\in W\}),
\]
where $\mathord{\uparrow}B$ consists of all supersets of members
of $B$ in its cube. The lower section of any increasing $D\supseteq A$
contains $\mathord{\uparrow}A_{i0}$. Hence, for the tests of
Proposition~\ref{prop:two},
\begin{equation}\label{eq:counts}
 x_i+v_i\le a,\quad t\le v_i,\quad
 u+d_i(D)\le x_i,\quad u\le a/2,\quad u\le a-K .
\end{equation}
The last bound follows at a maximizing coordinate when $K>0$.

There is another constraint in the auxiliary test at $i$.
Place $\mathord{\uparrow}A_{i0}$ below $E$ in that direction.
The resulting family contains $A$ and is increasing in every
direction $j\ne i$. Its lower $j$-section misses at least the average
missing fraction $(x_i+t)/2$. Counting those omissions and the
upper $j$-section omissions of $A$ yields
\begin{equation}\label{eq:cross}
 v_j+(x_i+t)/2\le a\qquad(j\ne i).
\end{equation}
When $x_i+t$ is large, the other $v_j$ must be small.
This will raise the lower bound for $C_w(E)$ in~\eqref{eq:au}.
The argument applies to arbitrary $A$.

Define $Q(v,x)$ as the maximum of $164$, $\min(180,120+240x)$
and the following additional terms when eligible,
\[
 \frac{675}{4}\quad\text{if }v\le39/250,\qquad
 180-81v\quad\text{if }v\le45/256 .
\]
Use one row of the following table for the entire vector.
\begin{center}\small
\begin{tabular}{@{}cll@{}}
\toprule
Case&Range&Weight $w_i$ with $v=v_i,\ x=x_i$\\
\midrule
I & $23/100<K$ & $135$\\
II & $2/9<K\le23/100$ & $150$\\
III & $95/512<K\le2/9$ & $\max(1080/7,\min(180,375/2-160v))$\\
IV & $41/256<K\le95/512$ & $Q(v,x)$\\
V & $K\le41/256$ & $\max(Q(v,x),169,180-69v)$\\
\bottomrule
\end{tabular}
\end{center}
In every case $135\le w_i\le180$. Large $K$ permits smaller
weights because it limits $u$ by~\eqref{eq:counts}.

\subsection{All auxiliary inequalities}
Fix $i,E$ as in~\eqref{eq:au}. We have $t\le K\le a<1/3$.
For each eligible term contributing to $w_i$, take an upper bound
$P(t)$ for that term and a lower bound $B$ for every $w_j$ with
$j\ne i$. With $s=s(E)$ we need only check
\begin{equation}\label{eq:margin}
 540(1-t)+Bs-(3+t)P(t)\ge0.
\end{equation}
For decreasing terms use $t\le v_i$. Table~\ref{tab:plain} gives
all the terms except those involving a minimum with 180. Each
line partitions the interval starting at zero using the listed
right endpoints, with successive lower bounds for $s$ from
Table~\ref{tab:profile}.

\begin{table}[ht]
\centering\small
\caption{Auxiliary margins for the constant and affine terms. The final
column gives the minimum after substituting the boundary bounds.}
\label{tab:plain}
\begin{tabular}{@{}rcllr@{}}
\toprule
$B$&$P(t)$&Right endpoints&Lower bounds for $s$&Minimum\\
\midrule
$135$&$135$&$a$&$2t$&$2565/256$\\
$150$&$150$&$1/6,\ 23/100$&$3t,\ 1/2$&$63/10$\\
$1080/7$&$1080/7$&$1/6,\ 2/9$&$3t,\ 1/2$&$0$\\
$164$&$164$&$1/6,\ 59/320,\ 95/512$&$3t,\ 1/2,\ 7/8-2t$&$1/64$\\
$164$&$675/4$&$7/48,\ 39/250$&$3t,\ t+5/16$&$19/1000$\\
$164$&$180-81t$&$1/6,\ 45/256$&$3t,\ 1/2$&$0$\\
$169$&$169$&$41/256$&$3t$&$83/128$\\
$169$&$180-69t$&$1/12,\ 1/8,\ 41/256$&$4t,\ 2t+1/8,\ 3t$&$0$\\
\bottomrule
\end{tabular}
\end{table}

For the remaining terms write $P(t)=\min(180,180+c(\beta-t))$.
The required parameters are
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Case&$B$&$c$&$\beta$&Last endpoint\\
\midrule
III&$1080/7$&$160$&$3/64$&$2/9$\\
IV, V&$164$&$240$&$883/16000$&$95/512$\\
IV, V&$675/4$&$240$&$15/256$&$95/512$\\
\bottomrule
\end{tabular}
\end{center}
For the second row suppose $x_i+t\le2a-2(39/250)$. Use this
bound for $x_i$ in $120+240x_i$, so that
$\beta=2a-2(39/250)-1/4$. Otherwise~\eqref{eq:cross} gives
$v_j\le39/250$ for every other $j$, hence $B=675/4$ is available.
Then use $x_i+t\le a$ and $\beta=a-1/4$ in the third row.

In these three rows take successively the first eight bounds on the
left of Table~\ref{tab:profile}, extending the last constant $1/2$
to $2/9$ in case III by the right half of the table. Split also at
$\beta$. Each row has minimum zero, with respective smallest positive
interval minima $275/224,\ 591/4000,\ 15/256$.
For clarity, all minima here and below use the following rule.
For any resulting quadratic $g$ on $[l,h]$ compute
\[
 U=(g(2)-2g(1)+g(0))/2,\qquad Z=g(1)-g(0)-U
\]
using the same polynomial even outside the interval. Take the
smaller endpoint value and include $g(-Z/(2U))$ if $U>0$
and $l<-Z/(2U)<h$. For example, for $B=P=164$ in the last
subinterval the margin is $540(1-t)+164(7/8-2t)-164(3+t)$,
equal to $1/64$ at $95/512$. In total there are $16+8+9+8=41$
intervals. This proves~\eqref{eq:au}.

\subsection{The principal inequality}
Fix $D$ as in~\eqref{eq:pr} and suppress $D$ in $s,T,d_i,u$.
If $s\ge4u$ then $C_w(D)\ge135s\ge540u$. Assume henceforth
$s<4u$, so $s<1$ and $u>1/12$ by Table~\ref{tab:profile}.
Case I is excluded by $u\le a-K$. In case II this bound gives
$u\le3/32$, and $150s\ge150(u+1/4)\ge540u$.

In case III we have $u\le63/512$ and, by~\eqref{eq:counts},
\[
 w_i\ge1105/8+160(u+d_i).
\]
Indeed $375/2-160a=1105/8$ and the displayed lower bound is
at most 180 since $d_i\le u$. In cases IV and V we have
\[
 w_i\ge\min(180,120+240(u+d_i)).
\]
For $u\le1/8$ the minimum is the second term. For
$u\ge17/128$ we instead use $v_i\le a-u-d_i\le45/256$,
which makes the term $180-81v_i$ available. For $u\ge19/128$ we
even have $K\le41/256$, so that $180-69v_i$ is available.

Whenever $w_i\ge b+c(u+d_i)$ for all $i$, with $c\ge0$ and
$b+cu\ge c/2$, Lemma~\ref{lem:moment} gives, for $0\le s_0\le s$,
\begin{equation}\label{eq:sub}
 C_w(D)\ge (b+cu)s+cT\ge (b+cu)s_0+cM(u,s_0).
\end{equation}
Table~\ref{tab:principal} evaluates the right side minus $540u$
by the quadratic rule above. The bound $s\ge s_0$ follows from
Table~\ref{tab:profile} except in the last line, where we impose
it as an extra hypothesis.
\begin{table}[ht]
\centering\small
\caption{Principal margins from~\eqref{eq:sub}. The last row assumes
$s\ge 3u+1/96$.}
\label{tab:principal}
\begin{tabular}{@{}llrrlr@{}}
\toprule
Case&Interval for $u$&$b$&$c$&$s_0$&Minimum\\
\midrule
III&$[1/12,15/128]$&$1105/8$&$160$&$u+1/4$&$2477/3072$\\
III&$[15/128,63/512]$&$1105/8$&$160$&$1/2-u$&$17/192$\\
IV, V&$[1/12,1/8]$&$120$&$240$&$u+1/4$&$0$\\
IV, V&$[17/128,9/64]$&$180-81a$&$81$&$3u+1/64$&$12645/32768$\\
IV, V&$[9/64,19/128]$&$180-81a$&$81$&$8u/3+1/16$&$8409/163840$\\
V&$[19/128,39/256]$&$180-69a$&$69$&$8u/3+1/16$&$27873/131072$\\
V&$[39/256,a/2]$&$180-69a$&$69$&$3u+1/96$&$65099/2949120$\\
\bottomrule
\end{tabular}
\end{table}

For $1/8\le u\le17/128$ in cases IV and V, take the chord
of the concave function $d\mapsto\min(180,120+240(u+d))$
from $0$ to $u$. This gives
\[
 u C_w(D)\ge u(120+240u)s+240(1/4-u)T .
\]
Here $u(120+240u)\ge120(1/4-u)$. As in~\eqref{eq:sub}, insert
$s_0=5u-1/4$ and $M(u,s_0)$ for $s,T$. Subtracting $540u^2$
leaves
\[
 \tfrac58(8u-1)^2(44u+7)\ge0.
\]

\subsection{A second split near the endpoint}\label{sec:end}
It remains to consider
\[
 39/256\le u\le a/2,\qquad
 s_0:=u+81/256\le s<S:=3u+1/96 ,
\]
where the lower bound comes from Table~\ref{tab:profile}.
Take $d=\max_i d_i$, which exists since $0<u<1$.
By the quadratic rule, the minimum of
$M(u,S)-(39/400)S$ on this interval for $u$ is
$22481/176947200>0$. Therefore
\[
 ds\ge T\ge M(u,s)\ge M(u,S)>(39/400)S,
 \qquad d>39/400.
\]
Split at a maximizing direction. With $z=u-d$ the upper and lower
sections miss fractions $z$ and $2u-z$. Denote their boundaries by
$r$ and $y$, respectively. The remaining imbalances are averages of
two nonnegative section imbalances. Thus
\begin{equation}\label{eq:split}
 s=u-z+(r+y)/2,\qquad
 T\ge (u-z)^2+\tfrac14M(2u-z,y),
\end{equation}
using only the lower section's squares.

In fact $z<1/128$. First $z\le a/2-39/400<15/256$ and
$2u-z=u+d>1/4$, using $2u>81/256-1/96$ from $s_0<S$.
If $z\ge1/128$, the bounds below from Table~\ref{tab:profile}
contradict $s<S$ by~\eqref{eq:split}. In the last two lines
$2u-z\le a-3/64<13/48$.
\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
Range of $z$&Bound for $r$&Bound for $y$&Lower bound for $s-S$\\
\midrule
$[1/128,3/64]$&$4z+1/48$&$2(2u-z)$&$0$\\
$[3/64,7/128]$&$3z+5/64$&$4(2u-z)-1/2$&
$2u-3z/2-27/128-1/96$\\
$[7/128,15/256]$&$2z+17/128$&$4(2u-z)-1/2$&
$2d-47/256-1/96$\\
\bottomrule
\end{tabular}
\end{center}
The second line uses $u\ge39/256,\ z\le7/128$ and the third
uses $d>39/400$ for nonnegativity.

We now have $r\ge7z$, whence $y\le Y(s):=2(s-u)-5z$.
The function $M$ is decreasing in its second argument on
$[0,\infty)$. By~\eqref{eq:split} and the weights in case V,
\[
 C_w(D)\ge(180-69(a-u))s+
 69\left((u-z)^2+\tfrac14 M(2u-z,Y(s))\right).
\]
Here $0\le Y(s_0)\le Y(s)\le1$ by the ranges above.
Replacing $s$ by $s_0$ decreases the right side by
Lemma~\ref{lem:moment}, since $180-69(a-u)>69/4$.
Write $\lambda=a/2-u$. After this substitution, subtracting $540u$
and expanding gives
\[
 \frac{69}{2}(\lambda^2+\lambda z)+\frac{152097}{512}\lambda
 +\frac{115}{4}z^2-\frac{1725}{1024}z+\frac{139869}{2621440}
 \ \ge\ \frac{105369}{2621440}>0 ,
\]
using only $0\le z\le1/128$ and $\lambda\ge0$.
This completes the proof of~\eqref{eq:pr}.

\begin{proof}[Proof of Theorem~\ref{thm:upper}]
The two inequalities now give positive weights satisfying
Lemma~\ref{lem:face} for $P_A$. Apply the lemma to
$H\cup\{\ep\}$ to get~\eqref{eq:aug}, which gives strict majority
in $H$ if $\ep$ was absent. Otherwise $H$ has a nonempty internal
row since $A\ne\ep$. When there are no internal singletons or pairs,
a minimal such row gives a strictly positive weighted sum.
\end{proof}

\paragraph{Why all the marks matter.}
Even at the sharp count of 55 on eight marks, neither $p$ nor $q$
need be abundant. Identify subsets with binary masks, using the two
highest bits for $p,q$. At empty exterior trace use the empty row
and masks 201 through 255. Let $H_i$ consist of these rows and the
full face missing $i$, for $i=p,q$. Each $H_i$ is union-closed
because the final segment is increasing. Take two disjoint groups
of three exterior elements each, indexed by $p,q$. For each $i$,
use $H_i$ at the four exterior traces obtained by deleting masks
$1,2,3,4$ of group $i$ from the full exterior set. Use all 256
internal subsets at the full exterior trace and no other rows.
This is union-closed, since deleted masks combine by intersection,
which is empty or another listed mask of the same group. There are
$56+8\cdot183+256=1776$ rows. Each of $p,q$ occurs in
$55+4\cdot55+4(64+55)+128=879<888$ rows.

\section{Obstructions from binary segments}\label{sec:lower}
We prove the lower bounds of Theorem~\ref{thm:limit}. Only
necessity in Proposition~\ref{prop:two} is needed. Set $F=75$,
so that the full auxiliary family gives $w_i\le25$.

For $m=0$ take the empty prescription. For $m=1,2$ take $A$ to
be all nonempty subsets of $W$. It is union-closed and increasing.
For $D=A$ every $d_i$ equals $u=2^{-m}$, so~\eqref{eq:pr}
would require $\sum_i w_i\ge75$, which is impossible.

\subsection{A triple and two low bits}
Suppose $i,j,k$ are distinct in $W$ and every row in $A$ meets
$\{i,j,k\}$. In~\eqref{eq:pr} take all sets meeting this triple.
The missing fraction and the three nonzero imbalances are $1/8$.
Consequently $w_i+w_j+w_k\ge75$, forcing all three weights to be
25. In~\eqref{eq:au} for $\ell$ off the triple use the same event,
giving $(3+1/8)w_\ell\le75(7/8)+75/8$ and $w_\ell\le24$.
In particular the auxiliary test at $i$ requires
\begin{equation}\label{eq:triple}
 100t\le24s(E)+d_j(E)+d_k(E)
 \qquad(E\supseteq A_{i1}\text{ increasing}).
\end{equation}

Set $d=m-1=n-3\ge2$. Label $W\setminus\{i\}$ by positions
$0,\ldots,d-1$, using positions $0,1$ for $j,k$. For an integer
$0\le b\le2^d$ define
\begin{align*}
 A_{i0}&=\{X\mid X\cap\{j,k\}\ne\ep\},\\
 A_{i1}&=E=\{X\mid \textstyle\sum_{\ell\in X}2^\ell\ge b\}.
\end{align*}
Both sections are increasing. A union involving an upper row stays
in the upper section, so $A$ is union-closed and $P_A$ generates
exactly $7\cdot2^{d-2}-b$ rows above the pair. Every row of $A$
meets the triple, so FC would imply~\eqref{eq:triple}.

Here $2^dt=b$ and $2^ds(E)=\Phi_d(b)$. For each bit $\ell$,
$2^dd_\ell(E)$ equals the number of zeros minus the number of ones
in that bit among $0,\ldots,b-1$. Full periods cancel, leaving
at most $2^\ell$. Thus $100b\le24\Phi_d(b)+3$ is necessary.
By integrality we have proved that $P_A$ fails FC whenever
\begin{equation}\label{eq:G}
 G_d(b):=25b-6\Phi_d(b)>0 .
\end{equation}
For example $d=9,b=31$ gives $\Phi_9(31)=129$ and $G_9(31)=1$,
so the necessary inequality fails by one unit.

\subsection{The first strict point}
For every $d\ge0$ let $b_d$ be the first integer $b$ satisfying
\eqref{eq:G}. It exists since $\Phi_d(2^d)=0$. The bit formulas
in Lemma~\ref{lem:profile} yield
\[
 G_{d+1}(2b)=2G_d(b),\qquad
 G_{d+1}(2b+1)=G_d(b)+G_d(b+1)-6
\]
whenever the arguments are in range. Write $p_d=G_d(b_d)>0$,
$q_d=G_d(b_d-1)\le0$. Start with $(b_0,p_0,q_0)=(1,25,0)$.
With $\eta=p_d+q_d-6$, the update is
\begin{equation}\label{eq:update}
 (b_{d+1},p_{d+1},q_{d+1})=
 \begin{cases}
  (2b_d-1,\eta,2q_d)&\eta>0,\\
  (2b_d,2p_d,\eta)&\eta\le0 .
 \end{cases}
\end{equation}
Indeed every earlier even point is nonpositive, and an odd point
between two nonpositive points of the old grid is negative.
For $d=2,\ldots,9$ this gives
\[
 b_d=1,\ 1,\ 1,\ 2,\ 4,\ 8,\ 16,\ 31 .
\]
Substitution in $7\cdot2^{d-2}-b_d$ proves all remaining lower
bounds in the table of Theorem~\ref{thm:limit}. The upper bounds
are Theorem~\ref{thm:upper} rounded up.

Define $L$ as the unique point in all the intervals
\[
 [L_d,H_d]=
 \left[\frac78-\frac{b_d}{2^{d+1}},
       \frac78-\frac{b_d-1}{2^{d+1}}\right].
\]
By~\eqref{eq:update} each is a half of the preceding one. In fact
$L$ lies strictly inside every interval. Otherwise some endpoint
would stay fixed forever. A fixed upper endpoint requires the first
branch indefinitely, decreasing $p_d$ by at least six each step.
A fixed lower endpoint requires the second branch indefinitely, so
$p_d$ doubles and $q_{d+1}-q_d=p_d-6$ eventually makes $q_d$
positive. Both are impossible. Thus for every $d\ge2$,
\[
 7\cdot 2^{d-2}-b_d=\lfloor L2^{d+1}\rfloor .
\]
For the decimal enclosure, iterate~\eqref{eq:update} 128 times,
giving
\[
 2^{129}L_{128}=574903003914706116764186660732578768276.
\]
Dividing this integer and its successor by $2^{129}$ proves the
two strict decimal bounds in Theorem~\ref{thm:limit}.

\subsection{The extremal limit}
Choose a failure $P_A$ with $|A|=M_m$ and $A$ union-closed.
Introduce one fresh mark $e$ and admit both choices of $e$ on
each prescribed row. The new face is union-closed and has $2M_m$
rows. Suppose the new prescription were FC. By
Lemma~\ref{lem:face} it has a nonzero nonnegative vector giving
nonnegative weighted sum on every extension. That vector assigns
positive total weight to $V$. Indeed the family consisting of the
empty set and all subsets of $V\cup\{e\}$ meeting $V$ is an
extension with the count of $e$ strictly below half.

Take any extension of $P_A$, relabeling its unmarked elements to
avoid $e$. Allowing both choices of $e$ on all rows yields an
extension of the new prescription. The balance of a mark, twice its count minus the number of rows,
is zero at $e$ and doubles at every old mark. Hence the restricted vector gives a
nonnegative sum on every old extension, contradicting failure.
This proves $M_{m+1}\ge2M_m$.

The fractions $M_m/2^m$ therefore converge to their supremum $R$.
The binary construction gives $R\ge L$ and Theorem~\ref{thm:upper}
gives $R\le433/512$. Subtracting the decimal lower bound for $L$
proves the gap estimate and completes Theorem~\ref{thm:limit}.
Whether $R=L$ remains open. Every fraction strictly above $R$
forces FC, and for every $c<R$ failures of fraction greater than
$c$ occur in all sufficiently large dimensions.

\appendix
\section{Proof of the single-face criterion}\label{app:face}
We give the argument of~\cite{flow} with the
\src{fc/atoms.md}{strict gain for a minimal row}. The transfer uses
the generator method of Aguilera~\cite[Lemma 7]{ag} and
Long~\cite[Lemmas 3--4]{long}.
Write
\[
 b_i(H)=2|\{X\in H\mid i\in X\}|-|H|,\qquad
 \sigma_f(H)=\sum_{i\in V}f_i b_i(H).
\]
For $i\in V$ and increasing $D\supseteq Q_{i1}$ on $V\setminus\{i\}$,
take the test family with full lower section at $i$ and upper section $D$. This is a union-closed extension of $Q$ inside $V$. Its score
$\sigma_f$ divided by $2^{n-1}$ is the margin
$C_f(D)-f_i u(D)$ of~\eqref{eq:single}, and only $b_i$ can be
negative.

\subsection{Why a common vector is necessary}
Suppose no nonnegative unit-sum vector satisfies all the tests.
On the probability simplex choose $f$ maximizing the minimum score
$\tau$ over the finite list of tests. This maximum exists and
$\tau<0$. For each $i$, set $\delta=-\tau/(2\cdot2^n)$ and test
the vector $(f+\delta e_i)/(1+\delta)$, where $e_i$ is the
coordinate unit vector. Some test $H_i$ has
\[
 \sigma_f(H_i)+\delta b_i(H_i)\le(1+\delta)\tau<\tau\le\sigma_f(H_i).
\]
Thus $b_i(H_i)<0$ and, since $b_i(H_i)\ge-2^n$,
$\sigma_f(H_i)\le\tau/2<0$.

Start with $H=\bigcap_i H_i$. While some mark $i$ is abundant,
let $U=V\cup\bigcup H$, introduce a fresh element $e$ and add
all rows
\[
 \{e\}\cup X,\qquad X\in (2^U\setminus2^V)\cup H_i .
\]
The internal family remains the original intersection. Union closure
holds since any union involving a new row either has a further
element outside $V$ or uses only members of $H_i$ after deleting
$e$. Each marked balance changes by exactly $b_j(H_i)$ in direction
$j$, because both cubes have zero marked balances. All balances
remain at least $-2^n$, since only the chosen mark can lose and its
previous balance was nonnegative. The score decreases by at least
$-\tau/2$ each time and is bounded below by $-2^n$. Termination
therefore gives an extension with every mark below half, contradicting
FC. This proves necessity.

\subsection{From increasing tests to arbitrary extensions}
Assume~\eqref{eq:single}. Orient the edges of $2^{V\setminus\{i\}}$
upwards, with weight $f_j$ on direction $j$. Let $c_f(D)$ be the
total weight of edges entering $D$ from outside. Put
\[
 E_i=\{Y\subseteq V\setminus\{i\}\mid
     Y\cap X\ne\ep\text{ for every }X\in Q\text{ with }i\in X\}.
\]
We claim
\begin{equation}\label{eq:cut}
 c_f(D)\ge f_i|D|\qquad(D\subseteq E_i).
\end{equation}
For increasing $D$, the upper family obtained by excluding the
complements of $D$ in $V\setminus\{i\}$ is increasing and contains
$Q_{i1}$. Its boundary weights are those of $D$ by reflection.
Thus~\eqref{eq:single} gives~\eqref{eq:cut}.

For general $D$ minimize $c_f(D)-f_i|D|$ over $D\subseteq E_i$,
choosing a largest minimizer. If the two sections in some direction
$k$ are $(B,C)$, consider instead $(B,B\cup C)$ and $(B\cap C,C)$.
Both lie in $E_i$ by monotonicity, and their sizes add to twice
the original size. In direction $k$ both entering counts equal
$|C\setminus B|$. In other directions the sum of costs is at most
twice the original by submodularity of entering edge counts. Indeed
for an edge $x\to y$ its contribution is
$\ind_{y\in D}-\ind_{\{x,y\}\subseteq D}$, a modular function
minus a supermodular one. Both replacements are minimizers, so
maximal size forces $B\subseteq C$. This holds in every direction
and proves the claim.

Group an extension by its part outside $V$. Each nonempty group
has an internal trace family $H\subseteq2^V$ that is union-closed
and stable under union with each row in $Q$. Scores add over the
groups. We prove $\sigma_f(H)\ge0$ for every such trace family.

Complement $H$ in $V$ to obtain an intersection-closed family
$\cf$. On the down-set $K$ of subsets of members of $\cf$ let $x(Y)$
be the least member of $\cf$ containing $Y$. Put
\[
 G_X=\{Y\in K\mid x(Y)=X\},\qquad J_X=|G_X|,\qquad
 v(Y)=1/J_{x(Y)}\quad(Y\in K)
\]
and put $v=0$ outside $K$. This function is decreasing. Indeed if
$X\subseteq Z$ in $\cf$, adjoining $Z\setminus X$ injects $G_X$
into $G_Z$, since the new closure lies inside $Z$ and contains
both $X$ and $Z\setminus X$.

Define $B_i$ as $E_i$ with $Q\cup H$ replacing $Q$. For $Y\in K$
with $i\notin Y$,
\[
 Y\in B_i\quad\Longleftrightarrow\quad i\in x(Y).
\]
In fact $V\setminus x(Y)$ is the largest row of $H$ disjoint from
$Y$. A disjoint row of $Q$ is contained in it by stability.
Apply~\eqref{eq:cut} to the positive level sets of $v\ind_{B_i}$
and integrate in height. The result is
\begin{equation}\label{eq:entry}
 f_i\sum_{Y\in B_i}v(Y)\le\sum_j f_j a_{ji},
\end{equation}
where $a_{ii}=0$ and $a_{ji}$ sums $v$ at the destinations of
$j$-edges entering $B_i$ in $2^{V\setminus\{i\}}$.
Indeed the integrated edge indicator gives the positive part of
the increment, which can be positive only on entry to $B_i$ since
$v$ is decreasing.

Let $\Delta_j$ sum $v(Y)-v(Y\cup\{j\})$ over $Y\subseteq V\setminus
\{j\}$. Each class $G_X$ has mass one, so
\[
 b_j(H)=\sum_{Y\in K}v(Y)(1-2\ind_{j\in x(Y)})
       =\Delta_j-2\sum_{Y\in B_j}v(Y).
\]
Together with~\eqref{eq:entry} this yields
\begin{equation}\label{eq:transfer}
 \sigma_f(H)\ge\sum_j f_j\left(\Delta_j-2\sum_i a_{ji}\right).
\end{equation}

\subsection{Counting transitions and keeping a strict gain}
For each $j$ the parenthesis in~\eqref{eq:transfer} is nonnegative.
Edges leaving $K$ give a nonnegative contribution and edges within
a class give zero. For edges between distinct classes group them by
$X\to Z$. Here $j\notin X$ and $Z=x(X\cup\{j\})$. All $Y\in G_X$
give such edges since the closed supersets of $Y\cup\{j\}$ are
exactly those of $X\cup\{j\}$. Set
\[
 h=|Z\setminus(X\cup\{j\})|,\qquad \rho=J_X/J_Z .
\]
Each edge enters precisely the $B_i$ for those $h$ extra coordinates.
The $J_X$ edges together contribute $1-\rho$ to $\Delta_j$ and
$h\rho$ to $\sum_i a_{ji}$. Their net contribution to the
parenthesis is $1-\rho-2h\rho$.
Adjoining $j$ and any subset of the extra coordinates to each
$Y\in G_X$ gives $2^hJ_X$ distinct members of $G_Z$ by intersection
with $X$. Hence $2^h\rho\le1$.

If $Z\setminus\{j\}\notin\cf$, adjoining all the extra coordinates
without $j$ gives another $J_X$ members of $G_Z$. Their closures
must contain $Z\setminus\{j\}$ and lie in $Z$, so must equal $Z$.
Thus $(2^h+1)\rho\le1$, which suffices since $2h\le2^h$.
If $Z\setminus\{j\}\in\cf$, group all $r$ transitions ending
at $Z$ in direction $j$. Their upper endpoints are disjoint, so
$\sum\rho\le1$. One transition starts at $Z\setminus\{j\}$ and
has $h=0$. Each other one has $2h\rho\le1$. Therefore
$\sum 2h\rho\le r-1\le\sum(1-\rho)$.
This proves nonnegativity and hence the sufficiency assertion by
weighted averaging.

For strictness take the group with empty exterior part, so that $H$
is the internal family and contains $\ep$. Let $R$ be a minimal
nonempty row of size $r\ge3$. Put $X=V\setminus R$ and take $j\in R$.
Then $V\setminus\{j\}\notin\cf$ since $\{j\}\notin H$. Adjoining
any nonempty subset of $R$ to a member of $G_X$ gives a member of
$G_V$. Indeed its closure has complement a proper subrow of $R$,
necessarily empty. This proves $J_V\ge(2^r-1)J_X$ and gives an
actual transition $X\to V$ with $h=r-1$. Its contribution is at
least $1-(2r-1)/(2^r-1)>0$. All other terms ending at $V$ in
this direction are individually nonnegative. As $f_j>0$, we obtain
a positive score, completing Lemma~\ref{lem:face}.

\section{Verification and provenance}\label{app:verify}
The \tree{} and file links refer to revision
\href{https://github.com/shenhuang343/frankl/commit/\rev}{\texttt{782435c10c801c82}}.
The repository contains
the \src{fc/pair-433.md}{$433/512$ proof},
the \src{fc/pair-limit.md}{construction and limit argument}
and the \src{fc/verification.md}{verification guide}.

\paragraph{Lean scope.}
In namespace \texttt{Frankl.PairClosure}, \sid{Pair433} proves
\texttt{prescribed} for generated rows and \texttt{augmented}
for~\eqref{eq:aug}. Its \texttt{strict} statement uses the count
in $H$ itself and excludes internal singletons and pairs. The
section comparison is in \sid{PairCrossCount} and the endpoint
estimate in \sid{PairPrincipalEnd}. Lean derives the affine bounds
by doubling and reflection. The interpolation check of
Table~\ref{tab:profile} is a separate verification. The written
reflection proof uses orthogonal expansion, whereas the formal
argument uses section induction for the energy estimate.

In \texttt{Frankl.PairCore}, \sid{PairDualEquivalence} proves
\texttt{reduced\_iff} with a positive scale and an infinite ambient
type for fresh labels. The extremal statements use natural number
labels, which allow every finite extension up to relabeling.
\sid{PairExactTwelve} proves \texttt{exact\_five\_twelve} for
$5\le n\le12$. The elementary lower bounds for $n=2,3,4$ in
Section~\ref{sec:lower} are separate from that statement.
In \texttt{Frankl.PairLimits}, \sid{PairLimitDigits} proves
\texttt{floor\_bad} and \texttt{decimal}, with the integer at
$d=128$ evaluated by the kernel. The theorems \texttt{monotone},
\texttt{peak\_limit}, \texttt{gap\_ends} and \texttt{gap\_width}
in \sid{PairLargest} concern the actual maxima and their limit.
The proof of the main bounds uses no externally supplied numerical
hypotheses.

\clearpage
\paragraph{Reproduction.}
From the repository root with the pinned Lean 4 toolchain
(\src{formal/lean-toolchain}{v4.37.1}), Python 3.10 or later and
Bash, run
\begin{verbatim}
set -eo pipefail
(cd formal && lake exe cache get && lake build Frankl.PairLargest)
for f in check_pair_433 check_pair_limit
do
  python3 -IBS "fc/$f.py" | diff -u "fc/$f.txt" -
done
\end{verbatim}
The \src{fc/check_pair_433.py}{rational check} covers the 23
boundary estimates, 41 auxiliary intervals and seven principal
quadratics. It checks the cubic identity at four distinct inputs
and the final bivariate quadratic on $\{0,1,2\}^2$, which suffice
by interpolation. The \src{fc/check_pair_limit.py}{limit check}
exhausts earlier counts through $d=19$, compares the recurrence
with bit sums through $d=160$, and checks failure certificates for
five through twelve marks. It tests the positive weights on all
149 qualifying inputs through six marks and 26 selected inputs
through twelve. These sample checks play no role in the proof of
the universal bound. Both scripts are independent of the Lean build.

\paragraph{AI disclosure.}
OpenAI Codex developed the arguments and generated most of the
exposition, formal proofs and computational checks in this project.
Shenhao Huang has only a partial understanding of the arguments.
The preprint has had no independent human peer review.

\end{document}